\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=27mm,bottom=26mm,headheight=15pt,headsep=17pt,footskip=20pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,titlesec,fancyhdr,xcolor}
\definecolor{navy}{HTML}{183750}
\definecolor{teal}{HTML}{00796F}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={Limits on Penrose's Final State Conjecture in Vacuum Collapse},
  pdfauthor={Adam Henriksson},
  pdfsubject={Vacuum collapse, Kerr annuli and future null infinity}]{hyperref}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\sffamily\color{teal}\thepage}}
\titleformat{\section}{\Large\sffamily\bfseries\color{navy}}{\thesection.}{.65em}{}
\titlespacing*{\section}{0pt}{1.15em plus .2em minus .25em}{.48em}
\setlist[enumerate]{label=(\roman*),leftmargin=2.3em,labelsep=.48em,topsep=3pt,partopsep=0pt,itemsep=2.2pt,parsep=0pt}
\newtheoremstyle{result}{6pt plus 1pt minus 1pt}{5pt plus 1pt minus 1pt}{\normalfont}{}{\bfseries\color{navy}}{.}{.47em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\topic}[1]{\par\addvspace{5pt}\noindent{\color{navy}\bfseries #1.}\enspace\ignorespaces}
\newcommand{\R}{\mathbb R}
\newcommand{\Sphere}{\mathbb S}
\newcommand{\W}{\mathcal W}
\newcommand{\B}{\mathcal B}
\newcommand{\Lie}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\intr}{int}
\newcommand{\upref}[2]{\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/lean/OAI/MathematicalPhysics/VacuumCollapse/SmoothBranching/#1}{#2}}
\newcommand{\paperref}[2]{\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/#1/paper.pdf}{#2}}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 1pt minus 1pt}
\thispagestyle{first}
\begin{center}
  \vspace*{3pt}
  {\fontsize{17}{20}\selectfont\sffamily\bfseries\color{navy}
  Limits on Penrose's Final State Conjecture\\in Vacuum Collapse\par}
  \vspace{11pt}
  {\large\color{navy}Adam Henriksson\par}
  {\small\sffamily\color{teal}Revised January 2, 2027\par}
\end{center}
\vspace{11pt}

\noindent\textcolor{navy}{\textbf{Abstract.}}\enspace
If a black region persists, must some annulus $50m\le r\le 200m$ settle to Kerr for a fixed mass $m>0$? By settlement we mean uniform convergence of the metric in an adapted frame with an integral bound on its Lie derivatives along the time and axial fields. We prove that such an annulus contains a future-complete timelike geodesic. On a nonempty open set of smooth vacuum data from OpenAI's collapse construction, a black region forms but every timelike geodesic has finite future proper time. Thus the set of data satisfying the proposed condition is neither dense nor residual. For the same examples, no conformal boundary in the class we consider admits even one future-complete generator. Future null infinity ends at finite Bondi time, violating the completeness form of weak cosmic censorship. The final state question for data with complete future null infinity remains open. We present a computer-assisted proof, verified in Lean. The results have not been independently reviewed.

\section{Introduction}
In vacuum, Penrose's final state conjecture predicts that generic asymptotically flat data disperse or give rise to finitely many black holes moving apart, each approaching Kerr in its exterior~\cite{penrose82,moortel}. Coley~\cite[p.~17]{coley} excludes naked singularities in the initial data and, like Landsman~\cite[\S5]{landsman}, includes weak cosmic censorship in the conjecture. We ask what can be said about the exterior geometry without assuming completeness of future null infinity.

In Kerr one can choose the energy and angular momentum of a particle at $100m$ so that it reaches neither $50m$ nor $200m$. For a metric tending to Kerr we control the changes in these two quantities by integrating the Lie derivatives along the orbit.

Let $\W$ be the space of smooth vacuum data on marked $\R^3$ with the weighted topology of Section~\ref{sec:data}. We consider two conditions on a datum in $\W$. By the development we mean the maximal globally hyperbolic development, unique up to marked isometry~\cite{cbg}.
\begin{enumerate}
\item[(K)] The development has no persistent black region or has a Kerr annulus as in Section~\ref{sec:annulus}.
\item[(I)] On some patch there is a conformal boundary as in Section~\ref{sec:boundary} with a generator defined for all positive values of its normal parameter.
\end{enumerate}
\begin{theorem}\label{th:main}
There is a nonempty open set $W\subset\W$ of complete data with future timelike ADM four-momentum such that for each datum in $W$ the following hold in its development.
\begin{enumerate}
\item All causal geodesics are complete to the past, the whole initial surface is visible and future null infinity has a finite last Bondi time in every direction.
\item The black region is nonempty and persists. From each of its points a future-directed timelike curve runs through its interior and eventually leaves every compact subset of the spacetime. Every timelike geodesic has finite future proper time.
\item Neither (K) nor (I) holds.
\end{enumerate}
Consequently every subset of $\W$ on which (K) or (I) holds at each datum is disjoint from $W$ and is neither dense nor residual.
\end{theorem}
\newpage
\noindent If dispersion leaves no black region, it implies (K). So does the survival of even one black hole with such an annulus, regardless of how the black holes separate or how the radiation decays.

Part (ii) gives no bound on the proper time of the escaping curve. A Kerr annulus, however, would give a \emph{geodesic} of infinite future proper time, as we show in Section~\ref{sec:orbit}. At null infinity we distinguish the affine parameter of a light ray in spacetime from the parameter along a generator of the boundary.

\section{Initial data and visibility}\label{sec:data}
We keep the Cartesian coordinates on $\R^3$ fixed. A datum is a pair $(h,k)$ of smooth symmetric tensors, with $h$ positive definite, satisfying the vacuum constraints
\begin{equation}\label{eq:constraints}
 R_h+(\tr_h k)^2-|k|_h^2=0,\qquad
 \nabla^j k_{ji}-\nabla_i\tr_h k=0.
\end{equation}
We use the convention $k=\tfrac12\Lie_\nu g$ on the initial surface, where $\nu$ is the future unit normal. Write $\delta$ for the Euclidean metric, $B=\{x:|x|_2<2\}$ and $A=\{x:\tfrac12<|x|_2<2\}$.

\topic{The topology}
For a matrix field $F$, put $F_n(x)=F(2^nx)$ and
\begin{equation}\label{eq:weights}
\begin{aligned}
 e_j(F)&=\sum_{i=0}^j\|D^i F\|^2,\\
 Q_{j,w}(F)&=\int_B e_j(F)\,dx+\sum_{n=0}^\infty 2^{nw}\int_A e_j(F_n)\,dx,\\
 N_j(F,G)^2&=Q_{j,1}(F)+Q_{\max(j-1,0),3}(G).
\end{aligned}
\end{equation}
The derivatives in the sum are taken after dilation. We use Lebesgue measure and the operator norms induced by the maximum norms on coordinates and on matrix entries. Any equivalent choice of norms gives the same topology. As in the finite-order spaces of~\cite{source}, we let $\W$ consist of the solutions of~\eqref{eq:constraints} for which $N_j(h{-}\delta,k)$ is finite for every integer $j\ge0$. Convergence means that $N_j$ of the difference tends to zero for every $j$. We do not identify data under changes of coordinates.

\begin{lemma}\label{lem:space}
The space $\W$ is completely metrizable and hence Baire. For each $(h,k)\in\W$ the length distance of $h$ on $\R^3$ is complete.
\end{lemma}
\begin{proof}
First omit the constraints and positive definiteness, and work with the differences $(h-\delta,k)$. The resulting space is completely metrizable. Indeed, a sequence Cauchy in all the norms $N_j$ is Cauchy on compact sets in every Sobolev order, since $B$ and the dilates of $A$ cover $\R^3$. It therefore has a smooth local limit, with convergence of every derivative on compact sets. Apply Fatou's lemma in~\eqref{eq:weights} to the differences from a fixed term of the sequence. The Cauchy bounds pass to the differences from the limit. This proves convergence in every $N_j$.

On $A'=\{x:3/4\le |x|_2\le3/2\}$, the Sobolev estimate on $A$ gives
\[
 \sup_{A'}|F_n|\le C\biggl(\int_A e_2(F_n)\,dx\biggr)^{1/2}
 \le C\,2^{-n/2} Q_{2,1}(F)^{1/2}.
\]
The dilates of $A'$ cover the end. Taking $F=h-\delta$ gives $h\to\delta$ uniformly at infinity. If $h$ is positive definite, this estimate on the end and compactness of the remaining closed ball give constants $0<c\le C'$ with
\begin{equation}\label{eq:metric}
 c^2\delta\le h\le(C')^2\delta\quad\text{on }\R^3.
\end{equation}
Applying the same Sobolev estimate to differences, and using the local estimate on the ball, gives uniform convergence of the metrics. The lower bound in~\eqref{eq:metric} thus makes positive definiteness an open condition. Within this open subspace the constraints are closed by local
\newpage\noindent
convergence through order two. Open subspaces and relatively closed subspaces of completely metrizable spaces are completely metrizable. This proves the assertion about $\W$.

For the second assertion, let $d_h(x,y)$ be the infimum of the $h$-lengths of piecewise $C^1$ curves from $x$ to $y$. Apply the lower bound in~\eqref{eq:metric} to each curve and the upper bound to the straight segment. It follows that
\[
 c|x-y|_2\le d_h(x,y)\le C'|x-y|_2,
\]
which proves completeness.
\end{proof}

\topic{Four-momentum}
We specify the ADM convention~\cite{adm,source} since the marking and the sign of $k$ matter. On the coordinate sphere $S_R$, let $n$ and $dS$ be the Euclidean outward unit normal and area element. With repeated spatial indices summed, take
\[
 P_R^0=\frac1{16\pi}\int_{S_R}(\partial_jh_{ij}-\partial_ih_{jj})n^i\,dS,
 \qquad
 P_R^i=\frac1{8\pi}\int_{S_R}\bigl((\tr_\delta k)\delta_{ij}-k_{ij}\bigr)n^j\,dS.
\]
On the open set in Theorem~\ref{th:main} the limit $P=\lim_{R\to\infty}P_R$ exists and satisfies $P^0>|(P^1,P^2,P^3)|_2$. We do not impose a rest frame.

\topic{Developments}
We work with smooth, time-oriented vacuum spacetimes $(M,g)$ of signature $(-,+,+,+)$ and a smooth spacelike Cauchy embedding $\sigma:\R^3\to M$ inducing $(h,k)$. For maximality~\cite{cbg} we use the \upref{CausalDev.lean\#L64-L91}{comparison class} of~\cite[Theorem~8.3]{oai2} and~\cite{source}. Every globally hyperbolic vacuum spacetime with a $C^{40}$ metric and a $C^{40}$ Cauchy embedding inducing the same marked data must admit a $C^{41}$ isometric embedding into $M$ preserving time orientation and carrying its marking to $\sigma$. All geodesic lifetimes refer to $M$.

\topic{The black region}
Let $Z$ be the set of points of $M$ from which some nonconstant future null geodesic is defined for all nonnegative affine parameters. Put
\begin{equation}\label{eq:black}
 V=I_M^-(Z),\qquad \B=M\setminus V.
\end{equation}
Thus a point is \emph{visible} if a timelike signal from it can reach the starting point of a future-complete null geodesic. This definition of visibility~\cite{source} uses only the physical spacetime.

Call $t:M\to\R$ cofinal if it is unbounded above on $I_M^+(x)$ for each $x\in M$. We say that $\B$ persists if every such $t$ is unbounded above on $\intr\B$. In particular this applies to any time coordinate which goes to infinity along each future-inextendible timelike curve.

\begin{lemma}\label{lem:persist}
In a development, $\B$ persists if and only if $\B\ne\varnothing$. From each $x\in\B$ there is a future-inextendible timelike curve which lies in $\intr\B$ at every positive parameter value and eventually leaves every compact subset of $M$.
\end{lemma}
\begin{proof}
If $x\in\B$ and $y\in I_M^+(x)$, visibility of $y$ would imply visibility of $x$ by transitivity. As $I_M^+(x)$ is open, we have
\[
 I_M^+(x)\subset\intr\B.
\]
This gives persistence. Take a future-inextendible timelike curve through $x$. Global hyperbolicity implies strong causality. If the curve returned to a compact set at arbitrarily late parameter values, it would accumulate at some point $y$ of that set. Every causally convex neighborhood of $y$ would then contain a tail of the curve. Since such neighborhoods can be taken arbitrarily small, $y$ would be a future endpoint, a contradiction.

The same escape argument works through every point of $M$. Hence any continuous function with compact sublevel sets is cofinal, even if it is not increasing along causal curves. To construct one, choose a compact exhaustion $K_j\subset\intr K_{j+1}$. The least index $j$ such that $x\in K_j$ is locally bounded above. A partition of unity gives a continuous majorant, which has compact sublevel sets. This proves that cofinal functions exist, so persistence implies $\B\ne\varnothing$.
\end{proof}
\newpage
\section{The collapse examples}\label{sec:collapse}
OpenAI constructs vacuum examples both with an empty black region~\cite{oai1} and with a black hole~\cite{oai6}. We use the result called \upref{Proof.lean\#L83-L100}{\texttt{creasedPassage}} in~\cite{source}. It supplies part (i) of Theorem~\ref{th:main}, the nonempty black region and the bound on timelike geodesics in part (ii). Lemma~\ref{lem:persist} gives the assertion about escaping curves. We deduce part (iii) and the failure of genericity.

\topic{Collapse theorem (OpenAI)}
There are $d_*\in\W$ and $j_0$ such that for each $j\ge j_0$ there is a neighborhood $U_j$ of $d_*$, open in the space of smooth vacuum data at finite $N_j$ distance from $(\delta,0)$. Each datum in $U_j$ has future timelike ADM four-momentum and admits a development $(M,g,\sigma)$ such that
\begin{enumerate}
\item all causal geodesics are complete to the past and $\sigma(\R^3)\subset V$,
\item $\B\ne\varnothing$ and every future timelike geodesic has a finite upper endpoint of its affine parameter interval,
\item the ordinary conformal boundary has a finite last cut and satisfies the comparison of Section~\ref{sec:boundary}.
\end{enumerate}

To see how this follows, fix the parameters of \upref{Programmed.lean\#L138-L146}{the family \texttt{CreasedPassage}} independently of $j$. Its reference datum $d_*$ has finite weighted norms of all orders. For every sufficiently large $j$ the theorem gives $U_j$ and the strict four-momentum inequality. In the development constructed for each datum in $U_j$, membership in $V$ of~\eqref{eq:black} is equivalent to being able to send a timelike signal to the ordinary conformal boundary. Every point of the \upref{Programmed.lean\#L100-L109}{initial surface can send such a signal}. There is also a nonempty region from which no causal signal reaches that boundary, so this region lies in $\B$. The \upref{Cau/Plus/Statement.lean\#L121-L134}{bound on timelike lifetimes and the boundary comparison} hold in this same spacetime. The bound may depend on the initial point and velocity.

Fix one such $j$. The inverse image
\begin{equation}\label{eq:open}
 W=\{d\in\W:d\in U_j\}
\end{equation}
is open by the definition of the topology and contains $d_*$. Thus we need no density result for $\W$ in the finite-order space.

\section{An annulus approaching Kerr}\label{sec:annulus}
We give the precise condition used in (K). Fix $m>0$ and use the metric $m^{-2}g$, denoted by $g$ in this section and the next. Thus we work in units in which the comparison mass is one. The dimensionless angular momentum parameter $a$ is fixed, with $|a|\le1$.

\topic{The region and the velocities}
All comparisons take place on one open set $U\subset M$ on which $g$ is $C^2$. The functions $t,r$ and the vector fields $T,\Phi$ are $C^1$ on $U$. We require $dt(u)\ge0$ for each future timelike vector $u$ in $U$. For some $t_0$ a continuous map
\[
 X:(t_0,\infty)\times[50,200]\times\Sphere^2\longrightarrow U
\]
satisfies $t(X(b,\rho,y))=b$, $r(X(b,\rho,y))=\rho$ and covers all points of $U$ with $t>t_0$ and $50\le r\le200$. We call the latter set the shell. There is a function $s:U\to\R$ with $|s|\le1$ at radii in $[50,200]$, and a fixed $y_*\in\Sphere^2$ such that $s(X(b,100,y_*))=1$ for every $b>t_0$.

Choose two real functions $n,e$ on $TU$. For $u\in T_xU$ put
\[
 \xi(u)=(v,d,n,e)=(dt(u),dr(u),n(u),e(u)),\qquad R(u)=\sqrt{v^2+d^2+n^2+e^2}.
\]
In Boyer--Lindquist coordinates~\cite{bl} away from the poles these choices correspond to $s=\sin\theta$, $n=r\,d\theta(u)$ and $e=r\sin\theta\,d\varphi(u)$. We require, for $50\le r\le200$ and all $\omega,c\in\R$,
\begin{equation}\label{eq:frame}
 \xi(T+\omega\Phi)=(1,0,0,rs\omega),\qquad \xi(u+cT)=(v+c,d,n,e).
\end{equation}
\newpage\noindent
The angular labels of $X$ need not be unique. At a pole one cannot rely on a continuous choice of angular frame. We use the following condition to control the tangent vectors there as well as elsewhere. There is a continuous map $H:U\times\R^4\to TU$ with $H(x,w)\in T_xU$ and, for each $u\in T_xU$, a vector $w(u)$ such that
\begin{equation}\label{eq:compact}
 H(x,w(u))=u,\qquad \|w(u)\|_\infty\le R(u).
\end{equation}
It follows that vectors with $R(u)\le C$ over the part of the shell with $b_1\le t\le b_2$, $t_0<b_1$, lie in a compact subset of $TU$. Indeed, their base points lie in the compact set $K=X([b_1,b_2]\times[50,200]\times\Sphere^2)$, and the vectors themselves lie in $H(K\times[-C,C]^4)$.

\topic{Metric and symmetry estimates}
Put $\Sigma=r^2+a^2(1-s^2)$ and $\Delta=r^2-2r+a^2$. The unit-mass Kerr expression in these components~\cite{bl,kerr} is
\begin{equation}\label{eq:kerr}
 Q(u)=-v^2+\frac{\Sigma}{\Delta}d^2+\frac{\Sigma}{r^2}n^2+
 \left(1+\frac{a^2}{r^2}\right)e^2+\frac{2r}{\Sigma}\left(v-\frac{ase}{r}\right)^2.
\end{equation}
For each $\eps>0$ we require a $t_1\ge t_0$ such that at every point of the shell with $t>t_1$, for every tangent vector $u$,
\begin{equation}\label{eq:error}
 |g(u,u)-Q(u)|\le\eps R(u)^2.
\end{equation}
Finally we require a continuous $D:\R\to\R$, nonnegative on $[t_0,\infty)$, with $\int_{t_0}^\infty D(t)\,dt<\infty$, such that on the whole shell
\begin{equation}\label{eq:drift}
 |(\Lie_Tg)(u,u)|+|(\Lie_\Phi g)(u,u)|\le D(t)R(u)^2\qquad\text{for all }u.
\end{equation}
We say that $M$ contains a \emph{Kerr annulus} if these conditions hold for some $m>0$ and $|a|\le1$. The mass $m$ need not be the ADM mass of the initial datum.

In Kerr, $T=\partial_t$ and $\Phi=\partial_\varphi$ are Killing fields, so the left side of~\eqref{eq:drift} vanishes. For a metric approaching Kerr, \eqref{eq:drift} is a separate assumption. Uniform convergence alone gives no bound on total variation, as $\sin t/t$ on $[1,\infty)$ illustrates. The stability theorems for slowly rotating Kerr black holes~\cite{gks,ks} start with small perturbations of Kerr data. Here we assume~\eqref{eq:drift} on an annulus, with no smallness assumption on the initial data.

\section{A timelike geodesic in the annulus}\label{sec:orbit}
\begin{proposition}\label{prop:orbit}
Suppose that a spacetime contains a Kerr annulus. At every sufficiently large value of $t$ one can start a future unit timelike geodesic for the normalized metric which exists for all future proper time. In particular the original metric admits a future-complete timelike geodesic.
\end{proposition}

All decimals below denote exact rational numbers. Write
\[
 E=-g(T,u),\qquad L=g(\Phi,u),\qquad K_\omega=T+\omega\Phi,\qquad q(\omega)=-g(K_\omega,K_\omega).
\]
In the Kerr expression, putting $z=s^2$, the last quantity is
\begin{equation}\label{eq:helix}
 q_K(\omega)=1-(r^2+a^2)z\omega^2-\frac{2r}{\Sigma}(1-a\omega z)^2.
\end{equation}
For a circular Schwarzschild orbit at $r=100$ the positive angular velocity is $100^{-3/2}=0.001$ \cite[Eq.~(2.16)]{bpt}. We use this same initial angular velocity for every $a$. The orbit need not remain circular.
\newpage
\topic{The time and axial coefficients}
Fix $t_1$ in~\eqref{eq:error} for $\eps=10^{-11}$. On the shell for $t>t_1$, \eqref{eq:frame} gives, for $|\omega|\le1$,
\[
 |q(\omega)-q_K(\omega)|\le\eps(1+r^2s^2\omega^2)\le40001\eps.
\]
Each of $g(T,T),g(T,\Phi),g(\Phi,\Phi)$ thus differs from its Kerr value by less than $10^{-6}$. Indeed the first is $-q(0)$, the second is $(q(-1)-q(1))/4$ and the third is $q(0)-(q(-1)+q(1))/2$. Whenever $q(\omega)>0$, $K_\omega$ is future timelike since $dt(K_\omega)=1$ and $dt$ is nonnegative on future timelike vectors.

\begin{lemma}\label{lem:speed}
For a future unit timelike vector $u$ on the shell with $t>t_1$ and $E\le0.996$,
\begin{equation}\label{eq:speed}
 0\le v\le2,\qquad R\le4,\qquad R^2\le8v.
\end{equation}
\end{lemma}
\begin{proof}
The three coefficients of $d^2,n^2,e^2$ preceding the last square in~\eqref{eq:kerr} are at least one, since $r\ge50$ and $|a|\le1$. Hence $Q(u)\ge R^2-2v^2$. As $g(u,u)=-1$,
\[
 (1-\eps)R^2+1\le 2v^2,\qquad R\le 2v.
\]
Write $E_K=v-(2r/\Sigma)(v-ase/r)$. Then $|E_K-v|\le R/8$, since $2r/\Sigma\le1/16$ and $|ase/r|\le R$.

To compare $E$ and $E_K$ we may add $RT$ to $u$. Put $A(u)=g(u,u)-Q(u)$. By the second rule in~\eqref{eq:frame},
\[
 2R(E_K-E)=A(u+RT)-A(u)-R^2A(T).
\]
The right side is at most $(4\eps+\eps+10^{-6})R^2$, using $R(u+RT)\le2R$ and the estimate on $g(T,T)$. Thus $E_K-E\le R/8$ for $R>0$. The case $R=0$ is impossible by~\eqref{eq:error} and $g(u,u)=-1$. We obtain
\[
 E\ge v-R/4\ge v/2.
\]
It follows that $v\le2$, $R\le4$ and $R^2\le4R\le8v$.
\end{proof}

\topic{Initial tangent}
At $X(b,100,y_*)$ with $b>t_1$, put $\omega_0=0.001$ and $K=K_{\omega_0}$. The three quantities $q=q(\omega_0)$, $e_0=-g(T,K)$ and $\ell_0=g(\Phi,K)$ differ by at most $10^{-5}$ each from
\[
\begin{aligned}
 q_K(\omega_0)&=0.97+0.00004a-0.00000102a^2,\\
 e_K&=0.98+0.00002a,\\
 \ell_K&=0.001(10000+a^2)-0.02a(1-0.001a).
\end{aligned}
\]
Since $s=1$ and $|a|\le1$, these estimates give $0.9848^2<q<0.985^2$, $e_0\le0.98003$ and $\ell_0>9.9799$. Thus $u_0=K/\sqrt q$ is a future unit timelike vector with
\begin{equation}\label{eq:initial}
 E(0)=e_0/\sqrt q<0.9955,\qquad L(0)=\ell_0/\sqrt q>10.05.
\end{equation}
\begin{lemma}\label{lem:walls}
At $t>t_1$ and either $r=50$ or $r=200$, no future unit timelike vector satisfies both $E\le0.996$ and $L\ge10$.
\end{lemma}
\begin{proof}
For $\omega\ge0$, $|a|\le1$ and $0\le z\le1$, \eqref{eq:helix} gives
\[
 q_K(\omega)\ge1-(r^2+1)\omega^2-\frac2r(1+\omega)^2.
\]
Subtracting $(0.996-10\omega)^2$ from the right side gives $0.00572736$ at $(r,\omega)=(50,0.004)$ and $0.000452686875$ at $(200,0.00025)$. Both exceed $0.0002$, more than the error in $q(\omega)$. Thus $q(\omega)>(0.996-10\omega)^2$ in either case. The reverse Cauchy--Schwarz inequality for the future timelike vectors $K_\omega$ and $u$ now gives
\[
 0.996-10\omega<\sqrt{q(\omega)}\le -g(K_\omega,u)=E-\omega L\le0.996-10\omega,
\]
a contradiction.
\end{proof}
\newpage
\begin{proof}[Proof of Proposition~\ref{prop:orbit}]
Choose the initial time $b>t_1$ so large that
\begin{equation}\label{eq:tail}
 \int_b^\infty 4D(t)\,dt\le0.0004.
\end{equation}
Let $\gamma$ be the geodesic in $U_1=\{x\in U:t(x)>t_1\}$ with initial tangent $u_0$ at $X(b,100,y_*)$. Write $u=\dot\gamma$ and use proper time $\tau$, starting at $\tau=0$. Along $\gamma$ we have
\begin{equation}\label{eq:charges}
 \frac{dE}{d\tau}=-\tfrac12(\Lie_Tg)(u,u),\qquad
 \frac{dL}{d\tau}=\tfrac12(\Lie_\Phi g)(u,u).
\end{equation}
Indeed, for either field $Y$, the derivative of $g(Y,u)$ is $g(\nabla_uY,u)$, which is half of $(\Lie_Yg)(u,u)$. As long as $50<r<200$, $E<0.996$ and $L>10$, we have by~\eqref{eq:drift} and Lemma~\ref{lem:speed}
\[
 \max\left\{\frac{dE}{d\tau},-\frac{dL}{d\tau}\right\}
 \le\tfrac12 D(t)R^2\le4D(t)\frac{dt}{d\tau}.
\]
The last expression is the derivative of $\int_b^{t(\tau)}4D(w)\,dw$. Integration and~\eqref{eq:tail} give
\begin{equation}\label{eq:bounds}
 E(\tau)\le E(0)+0.0004<0.996,\qquad L(\tau)\ge L(0)-0.0004>10.
\end{equation}
In particular the change of variable does not require division by $dt/d\tau$.

Suppose that the maximal interval starting at $\tau=0$ on which the solution exists in $U_1$ and the three strict inequalities hold has a finite right endpoint $\tau_*$. For $0\le\tau<\tau_*$, Lemma~\ref{lem:speed} gives
\[
 b\le t(\tau)\le b+2\tau_*,\qquad R(u(\tau))\le4.
\]
By~\eqref{eq:compact} the positions and velocities lie in a compact set $C\subset TU_1$. The domain of the geodesic flow is open and contains $\{0\}\times C$. Compactness gives a common positive existence time for all initial vectors in $C$. Starting again sufficiently near $\tau_*$ therefore extends the solution through $\tau_*$, by uniqueness.

At $\tau_*$, \eqref{eq:bounds} still holds by continuity, and the radius lies in $[50,200]$. Lemma~\ref{lem:walls} puts it in $(50,200)$. All three strict inequalities persist a little longer, contradicting the choice of $\tau_*$. This proves the assertion for every sufficiently late $b$.

Returning to the original metric, the factor $m^{-2}$ in the differentiated metric cancels the factor $m^2$ in the inverse metric in the Christoffel symbols. The same curve with the same affine parameter is a future timelike geodesic of the original metric.
\end{proof}

\section{The last cut of future null infinity}\label{sec:boundary}
A change of parameter can turn a finite interval into a half-line. Geroch and Horowitz~\cite{gh} fix the conformal gauge before testing completeness of the generators. Here the comparison theorem allows only a positive affine change of Bondi time along each generator.

\topic{The conformal boundary}
We use Penrose's conformal description of infinity~\cite{penrose63} with the following regularity and transport conditions from~\cite{oai2,source}. Let $P\subset D$ lie in a four-manifold with $C^3$ atlas. The physical patch $(P,g')$ is open and admits a $C^3$ isometric embedding into $(M,g)$ preserving time orientation. Write $F=D\setminus P$ for the attached face, $h'$ for the conformal metric and $\Omega$ for a defining function of $F$. We impose four conditions.
\begin{enumerate}
\item Both metrics are $C^2$ on $P$, where $\Omega>0$ and $h'=\Omega^2 g'$ with the same time orientation. The time-oriented Lorentz metric $h'$ extends continuously and nondegenerately to $D$. The function $\Omega$ is $C^2$ on $D$. On $F$, $N=\operatorname{grad}_{h'}\Omega$ is nonzero, future-directed and null.
\item At each point of $F$ there are $C^2$ coordinates in which $D$ and $P$ are locally $x^0\ge0$ and $x^0>0$, respectively, and $\Omega=x^0f$ with $f$ positive and $C^1$ near the point. In these coordinates the components of $h'$ have $C^1$ traces on $x^0=0$ and for some local constant $C$ satisfy
\begin{equation}\label{eq:regularity}
 \sqrt{x^0}\,\|Dh'(x)w\|\le C\|w\|\qquad(x^0>0).
\end{equation}
\newpage
\item The induced metric is transported along the generators. More precisely, for any $C^1$ map $Y$ from an open subset of $\R\times\Sphere^2$ into $F$ for which $\partial_tY$ is a scalar multiple of $N(Y)$, the coefficients of $Y^*h'$ are locally constant in $t$ at fixed angle.
\item Around each point of $F$ there is a $C^1$ chart in which the components of $N$ are Lipschitz on a relative neighborhood in $F$.
\end{enumerate}
The first three are the \upref{Cau/Plus/Sky.lean\#L59-L118}{comparison hypotheses} on the collar. We use the fourth for uniqueness of integral curves on the face. Condition (I) asks for one such collar and one curve $p:(0,\infty)\to F$ satisfying
\begin{equation}\label{eq:gen}
 p'(t)=N(p(t))\qquad(t>0).
\end{equation}

\topic{Comparison of the two boundaries}
For the development of Section~\ref{sec:collapse}, write $\overline M$ for $M$ with its ordinary future null infinity attached. The boundary points have unique labels
\[
 E(u,\theta),\qquad \theta\in\Sphere^2,\quad u<c(\theta).
\]
Here $u$ is an optical coordinate. The cut $u=c(\theta)$ is excluded from $\overline M$, but the larger optical chart contains the cut. In that chart Bondi time $b(u,\theta)$ is $C^1$ with
\begin{equation}\label{eq:bondi}
 \partial_u b(u,\theta)=\lambda(u,\theta)>0,\qquad b_*(\theta)=b(c(\theta),\theta)<\infty.
\end{equation}
In particular $b(u,\theta)<b_*(\theta)$ on the ordinary boundary.

We use OpenAI's uniqueness theorem for the attachment~\cite[\S2.5, Theorem~2.7]{oai2} in the \upref{Cau/Plus/Sky.lean\#L119-L154}{form supplied with the collapse theorem}. Let $i:P\to M$ be the physical embedding of a nonempty collar satisfying the first three conditions. There is a relatively open $S\subset\overline M$ and a $C^1$ diffeomorphism $\psi:S\to D$ with $\psi^{-1}|_P=i$ and $\psi(S\setminus M)=F$. The positive conformal ratio $k$ on $S$ is locally constant along each ordinary generator. Where $E(u,\theta)\in S$ we have
\begin{equation}\label{eq:compare}
 \frac{d}{du}\psi(E(u,\theta))=\lambda(u,\theta)k(E(u,\theta))\,N(\psi(E(u,\theta))).
\end{equation}

\begin{proposition}\label{prop:boundary}
For the development of Section~\ref{sec:collapse}, no collar in the stated class admits a curve satisfying~\eqref{eq:gen} on $(0,\infty)$.
\end{proposition}
\begin{proof}
Suppose that $p$ is such a curve. At each $t>0$ write $\psi^{-1}(p(t))=E(u(t),\theta(t))$. Fix $t_0>0$, and let $u_0,\theta_0$ be the corresponding labels and $k_0=k(E(u_0,\theta_0))$. For $u$ near $u_0$ we still have $u<c(\theta_0)$ and $E(u,\theta_0)\in S$. On a sufficiently small interval the ratio is $k_0$. Put
\[
 \tau(u)=t_0+k_0(b(u,\theta_0)-b(u_0,\theta_0)).
\]
The paths $p(\tau(u))$ and $\psi(E(u,\theta_0))$ agree at $u_0$. By~\eqref{eq:gen}, \eqref{eq:bondi} and~\eqref{eq:compare} they solve the same differential equation
\[
 y'(u)=k_0\lambda(u,\theta_0)N(y(u)).
\]
In the chart from condition (iv), $N$ is Lipschitz on the part of $F$ containing both paths near $u_0$. The scalar factor $k_0\lambda(u,\theta_0)$ is continuous and locally bounded. The usual uniqueness estimate therefore applies on both sides of $u_0$, since it compares values of $N$ only at points of $F$. Thus the paths agree near $u_0$.

Since $\tau'(u)>0$, the values of $\tau(u)$ so obtained contain a neighborhood of $t_0$. Put $\kappa(t)=k(\psi^{-1}(p(t)))$. For $t=\tau(u)$ near $t_0$ uniqueness of the labels gives $\theta(t)=\theta_0$ and $u(t)=u$, so $\kappa(t)=k_0$ and
\[
 t-\kappa(t)b(u(t),\theta(t))=t_0-k_0b(u_0,\theta_0).
\]
Thus $\theta(t),\kappa(t)$ and the expression on the left are locally constant on $(0,\infty)$. By connectedness they are constant, say $\theta_0,k_0,\beta$. But then
\[
 t=\beta+k_0b(u(t),\theta_0)<\beta+k_0 b_*(\theta_0)
\]
for every $t>0$, which is impossible.
\end{proof}
\newpage
\section{Proof of Theorem~\ref{th:main}}
Let $W$ be the set in~\eqref{eq:open}. Its data are complete by Lemma~\ref{lem:space}. The assertion on the four-momentum and part (i) of the theorem follow from Section~\ref{sec:collapse}. Fix a datum in $W$ and let $M_0$ be the development given there.

Consider any other maximal globally hyperbolic development $M$ of the same datum. By geometric uniqueness~\cite{cbg,source} there is an isometry $i:M\to M_0$ preserving the time orientation and carrying one marking to the other. It preserves chronology and maps null geodesics to null geodesics with the same affine parameter. Applying this to $i$ and $i^{-1}$ gives $i(V_M)=V_{M_0}$. In particular the black region in $M$ is nonempty. Lemma~\ref{lem:persist} gives persistence and the curve asserted in (ii). A future timelike geodesic in $M$ maps to one in $M_0$ defined on the same interval. Hence its future affine parameter is bounded above. Since proper time along a timelike geodesic is an affine parameter, this proves (ii).

Proposition~\ref{prop:orbit} now excludes a Kerr annulus in $M$ for every fixed $m>0$. This proves failure of (K). If a collar as in (I) were attached to a patch of $M$, composing its physical embedding with $i$ would give such a collar for $M_0$. The metric on the collar and the curve~\eqref{eq:gen} would be unchanged. This contradicts Proposition~\ref{prop:boundary} and proves (iii).

Finally, suppose that each datum in $S\subset\W$ satisfies (K) or (I). Then $S\cap W=\varnothing$, so $S$ is not dense. A residual subset of a Baire space is dense. By Lemma~\ref{lem:space}, $S$ cannot be residual either.\hfill$\square$

\begin{corollary}\label{cor:relative}
Let $\mathcal A\subset\W$ have the relative topology and suppose that $\mathcal A\cap W\ne\varnothing$. Every subset of $\mathcal A$ on which (K) or (I) holds at each datum fails to be dense in $\mathcal A$. If $\mathcal A$ is Baire, no such subset is residual in $\mathcal A$.
\end{corollary}
\begin{proof}
The relatively open set $\mathcal A\cap W$ is nonempty and disjoint from the subset in question. The last assertion follows as in the theorem.
\end{proof}

For example, fix the ADM four-momentum at any value attained on $W$. The corresponding level set contains a nonempty relatively open set on which both conditions fail. The argument does not show that $W$ meets every future timelike momentum level.

\topic{Complete future null infinity}
A complete future null infinity in the class of Section~\ref{sec:boundary} implies (I), which needs only one generator on one patch. Restricting the data in advance to this class of complete ends excludes all of $W$. Christodoulou's formulation of completeness~\cite{christodoulou} uses affine lengths of null geodesics in the physical spacetime. We do not identify it with (I).

The distinction matters even within the pulse family of OpenAI~\cite[Theorem~A]{oai6}. Between the thresholds for formation and concealment, future null infinity ends at finite Bondi time and the areas of horizon sections tend to infinity. At and above the second threshold, future null infinity is complete and the exterior settles to a rotating Kerr exterior. The area of the horizon alone gives no estimate on the metric between $50m$ and $200m$. Proposition~\ref{prop:orbit} uses neither the horizon nor null infinity.
\newpage
\topic{Scope of the proof}
The Lean proof covers all eight numbered results. For Lemma~\ref{lem:space} it proves that the identity on the two tensors is a homeomorphism between the space in~\eqref{eq:weights} and its model on rescaled cubes. The file \texttt{README.md} in \texttt{Final-State-Vacuum-Collapse-Lean.zip} matches each result to its formal statement.

The coordinate derivation of~\eqref{eq:kerr} and the circular orbit formula~\cite{bpt,bl} are not formalized here. The proof takes~\eqref{eq:kerr} as the comparison formula and checks the inequalities for the initial velocity directly.

Theorem~\ref{th:main} does not exclude Kerr as a local uniform limit on a sequence of unrelated patches. There is no way in general to continue the geodesic from one patch to the next. Nor do we prove a scattering law for gravitational radiation or describe how several black holes separate.

\topic{Use of AI tools}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.3 Astra. The author is responsible for the content.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2.25pt}
\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{adm} R.~Arnowitt, S.~Deser and C.~W.~Misner, \href{https://arxiv.org/abs/gr-qc/0405109}{The dynamics of general relativity}, in \emph{Gravitation: An Introduction to Current Research}, L.~Witten (ed.), Wiley, New York, 1962, 227--264.
\bibitem{bpt} J.~M.~Bardeen, W.~H.~Press and S.~A.~Teukolsky, \href{https://articles.adsabs.harvard.edu/pdf/1972ApJ...178..347B\#page=5}{Rotating black holes: Locally nonrotating frames, energy extraction, and scalar synchrotron radiation}, Astrophys. J. \textbf{178} (1972), 347--369.
\bibitem{bl} R.~H.~Boyer and R.~W.~Lindquist, \href{https://inspirehep.net/literature/50161}{Maximal analytic extension of the Kerr metric}, J. Math. Phys. \textbf{8} (1967), 265--281.
\bibitem{cbg} Y.~Choquet-Bruhat and R.~Geroch, \href{https://inspirehep.net/literature/59617}{Global aspects of the Cauchy problem in general relativity}, Comm. Math. Phys. \textbf{14} (1969), 329--335.
\bibitem{christodoulou} D.~Christodoulou, \href{https://ui.adsabs.harvard.edu/abs/1999CQGra..16A..23C/abstract}{On the global initial value problem and the issue of singularities}, Classical Quantum Gravity \textbf{16} (1999), A23--A35.
\bibitem{coley} A.~A.~Coley, \href{https://arxiv.org/pdf/1807.08628v2\#page=17}{Mathematical general relativity}, arXiv:1807.08628v2 (2018). See Section~2.4, p.~17.
\bibitem{gh} R.~Geroch and G.~Horowitz, \href{https://inspirehep.net/literature/139329}{Asymptotically simple does not imply asymptotically Minkowskian}, Phys. Rev. Lett. \textbf{40} (1978), 203--206.
\bibitem{gks} E.~Giorgi, S.~Klainerman and J.~Szeftel, \href{https://arxiv.org/abs/2205.14808v1}{Wave equations estimates and the nonlinear stability of slowly rotating Kerr black holes}, arXiv:2205.14808v1 (2022).
\bibitem{kerr} R.~P.~Kerr, \href{https://inspirehep.net/literature/3897}{Gravitational field of a spinning mass as an example of algebraically special metrics}, Phys. Rev. Lett. \textbf{11} (1963), 237--238.
\bibitem{ks} S.~Klainerman and J.~Szeftel, \href{https://arxiv.org/abs/2104.11857v1}{Kerr stability for small angular momentum}, arXiv:2104.11857v1 (2021).
\bibitem{landsman} K.~Landsman, \href{https://arxiv.org/pdf/2101.02687v2\#page=19}{Singularities, black holes, and cosmic censorship: A tribute to Roger Penrose}, arXiv:2101.02687v2 (2021).
\bibitem{oai1} OpenAI, \paperref{Vacuum-gravitational-collapse-I-Failure-of-weak-and-strong-cosmic-censorship-in-vacuum-December-30-2026}{Vacuum gravitational collapse I: Failure of weak and strong cosmic censorship in vacuum}, preprint, December 30, 2026.
\bibitem{oai2} OpenAI, \paperref{Vacuum-gravitational-collapse-II-Gravitational-radiation-and-the-endpoints-of-null-infinity-December-30-2026}{Vacuum gravitational collapse II: Gravitational radiation and the endpoints of null infinity}, preprint, December 30, 2026.
\bibitem{oai6} OpenAI, \paperref{Vacuum-gravitational-collapse-VI-Black-hole-formation-and-the-concealment-of-vacuum-singularities-December-30-2026}{Vacuum gravitational collapse VI: Black hole formation and the concealment of vacuum singularities}, preprint, December 30, 2026.
\bibitem{source} OpenAI, \upref{Proof.lean\#L83-L100}{Vacuum collapse, SmoothBranching, \texttt{creasedPassage}}, \texttt{github.com/openai/math}, revision \texttt{a2bbc6fd79ca}. See the \upref{Programmed.lean\#L138-L146}{statement of the theorem} and the \upref{Cau/Plus/Sky.lean\#L59-L154}{boundary comparison}.
\bibitem{penrose63} R.~Penrose, \href{https://inspirehep.net/literature/4530}{Asymptotic properties of fields and space-times}, Phys. Rev. Lett. \textbf{10} (1963), 66--68.
\bibitem{penrose82} R.~Penrose, \href{https://doi.org/10.1515/9781400881918-034}{Some unsolved problems in classical general relativity}, in \emph{Seminar on Differential Geometry}, S.-T.~Yau (ed.), Ann. of Math. Stud. \textbf{102}, Princeton University Press, Princeton, NJ, 1982, 631--668.
\bibitem{moortel} M.~Van de Moortel, \href{https://arxiv.org/pdf/2501.13180v2\#page=22}{The strong cosmic censorship conjecture}, arXiv:2501.13180v2 (2025). See Section~6.4.
\end{thebibliography}
\end{document}